\documentclass[11pt,a4paper]{article}
\usepackage[inner=27mm,outer=27mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype,xcolor,fancyhdr,fancyvrb}
\usepackage{upquote}
\usepackage{tikz}
\usepackage{hyperref}
\definecolor{ink}{RGB}{20,57,79}
\definecolor{link}{RGB}{12,82,104}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  pdftitle={Strict unimodality of the logarithmic derivative of susceptibility in the critical random graph},
  pdfauthor={},pdfsubject={Critical Erdos-Renyi random graphs and the Janson-Warnke questions}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\ls}{\lambda_*}
\newcommand{\gs}{g_*}
\newcommand{\fs}{f_*}
\newcommand{\cs}{c_*}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ee}{\mathrm e}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\refsec}[1]{Section~\ref{#1}}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}}{}#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries\color{ink} Strict unimodality of the logarithmic derivative\\[3pt]
   of susceptibility in the critical random graph\par}
\end{center}
\begin{abstract}
Let \(C(v)\) be the component of a fixed vertex \(v\) in
\(G(n,n^{-1}+\lambda n^{-4/3})\). Write \(f(\lambda)\) for the limit
of \(n^{-1/3}\mathbb E|C(v)|\).
Janson and Warnke asked whether \(g=(\log f)'\) is unimodal with a
unique maximum. We prove that \(g\) increases strictly up to
\(\lambda_*=1.008817680289224\ldots\) and decreases strictly
thereafter, with \(g''(\lambda_*)<0\). This confirms their conjecture
that \(\lambda_*>1\). We bound \(g'\) analytically on the tails.
On \([-3,3]\) an integer calculation certifies that \(g'\) changes
sign exactly once. Starting from the integral formula for \(f\),
we formalized the proof in Lean~4 with Mathlib.
\end{abstract}

\sect{The question}\label{intro}
In \(G(n,p)\) each edge is present independently with probability
\(p\). Fix a vertex \(v\). The expected size of its component \(C(v)\)
is the susceptibility
\[
  \chi_n(p)=\E_p|C(v)|=\frac1n\E_p\sum_i |C_i|^2,
\]
where the \(C_i\) are the components. At what value of \(p\) does a
small increase in edge probability give the largest percentage increase
in susceptibility?

In the critical window, Janson and Warnke~\cite[Theorem~1.3]{JW} set
\begin{equation}\label{window}
 p_n(\lambda)=n^{-1}+\lambda n^{-4/3},\qquad
 F_n(\lambda)=n^{-1/3}\chi_n(p_n(\lambda)).
\end{equation}
For each fixed \(\lambda\in\R\) they proved that
\[
 F_n(\lambda)\longrightarrow f(\lambda)>0,\qquad
 (\log F_n)'(\lambda)\longrightarrow g(\lambda):=(\log f)'(\lambda).
\]
The plot just after their Theorem~1.3 makes it hard to tell whether
\(g\) peaks at \(1\) or slightly to the right. Indeed, the maximum
exceeds \(g(1)\) by only \(1.55\cdot10^{-5}\) to three significant
figures (Figure~\ref{fig:profile}). They asked whether the maximizer
is unique and whether \(g\) is unimodal.

\begin{theorem}\label{main}
There is exactly one zero \(\ls\) of \(g'\).
\[
 g'(\lambda)>0\quad(\lambda<\ls),\qquad g''(\ls)<0,\qquad
 g'(\lambda)<0\quad(\lambda>\ls).
\]
The unique global maximizer satisfies
\[
 1.008817680289224<\ls<1.008817680289225.
\]
\end{theorem}

The \hyperref[reproduce]{Lean~4 proof} of Theorem~\ref{main} takes
the integral in~\eqref{fk} as the definition of \(f\).
Janson and Warnke~\cite{JW} showed that \(F_n\) converges to this integral.

The estimates on the two tails take the form
\begin{equation}\label{tails}
 r^2g'(-r)>\frac{241}{972},\qquad
 r^2g'(r)<-\frac18\qquad(r\ge3).
\end{equation}
Table~\ref{numbers} gives a narrower interval for \(\ls\) and bounds
for \(\gs=g(\ls)\), \(\fs=f(\ls)\) and \(\cs=-g''(\ls)\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize,line join=round]
\begin{scope}[x=1.025cm,y=2.90cm]
 \node[anchor=west] at (-0.54,1.34) {\(\boldsymbol{g(\lambda)}\)};
 \foreach \y in {0.4,0.8,1.2}{
   \draw[black!16] (0,\y)--(6,\y);
   \node[left] at (0,\y) {\(\y\)};}
 \draw[black!55] (0,1.2)--(0,0.2)--(6,0.2);
 \foreach \x/\lab in {0/-3,1/-2,2/-1,3/0,4/1,5/2,6/3}{
   \draw[black!55] (\x,0.2)--(\x,0.17) node[below,text=black] {\(\lab\)};}
 \draw[black!60,densely dashed] (4.008818,0.2)--(4.008818,1.134890);
 \draw[link,line width=1.1pt] plot coordinates {
(0.000000,0.318050) (0.062500,0.323968) (0.125000,0.330085)
(0.187500,0.336408) (0.250000,0.342946) (0.312500,0.349709)
(0.375000,0.356706) (0.437500,0.363947) (0.500000,0.371442)
(0.562500,0.379202) (0.625000,0.387237) (0.687500,0.395559)
(0.750000,0.404179) (0.812500,0.413109) (0.875000,0.422361)
(0.937500,0.431948) (1.000000,0.441880) (1.062500,0.452172)
(1.125000,0.462834) (1.187500,0.473879) (1.250000,0.485319)
(1.312500,0.497165) (1.375000,0.509429) (1.437500,0.522119)
(1.500000,0.535246) (1.562500,0.548817) (1.625000,0.562840)
(1.687500,0.577318) (1.750000,0.592256) (1.812500,0.607653)
(1.875000,0.623508) (1.937500,0.639815) (2.000000,0.656568)
(2.062500,0.673753) (2.125000,0.691354) (2.187500,0.709351)
(2.250000,0.727719) (2.312500,0.746427) (2.375000,0.765438)
(2.437500,0.784711) (2.500000,0.804198) (2.562500,0.823845)
(2.625000,0.843592) (2.687500,0.863374) (2.750000,0.883117)
(2.812500,0.902746) (2.875000,0.922177) (2.937500,0.941324)
(3.000000,0.960095) (3.062500,0.978396) (3.125000,0.996132)
(3.187500,1.013203) (3.250000,1.029512) (3.312500,1.044963)
(3.375000,1.059460) (3.437500,1.072912) (3.500000,1.085232)
(3.562500,1.096339) (3.625000,1.106156) (3.687500,1.114618)
(3.750000,1.121665) (3.812500,1.127249) (3.875000,1.131329)
(3.937500,1.133877) (4.000000,1.134875) (4.062500,1.134316)
(4.125000,1.132205) (4.187500,1.128557) (4.250000,1.123398)
(4.312500,1.116766) (4.375000,1.108710) (4.437500,1.099285)
(4.500000,1.088559) (4.562500,1.076607) (4.625000,1.063512)
(4.687500,1.049362) (4.750000,1.034253) (4.812500,1.018284)
(4.875000,1.001559) (4.937500,0.984183) (5.000000,0.966264)
(5.062500,0.947909) (5.125000,0.929223) (5.187500,0.910311)
(5.250000,0.891272) (5.312500,0.872202) (5.375000,0.853191)
(5.437500,0.834324) (5.500000,0.815677) (5.562500,0.797319)
(5.625000,0.779310) (5.687500,0.761702) (5.750000,0.744539)
(5.812500,0.727855) (5.875000,0.711678) (5.937500,0.696025)
(6.000000,0.680907)
 };
 \fill[ink] (4.008818,1.134890) circle (1.7pt);
 \node at (3,-0.064) {\(\lambda\)};
\end{scope}
\begin{scope}[shift={(7.75cm,0)},x=0.3075cm,y=0.90625cm]
 \begin{scope}[shift={(0,1.84)}]
 \node[anchor=west] at (-1.84,2.448) {\(\boldsymbol{10^5\bigl(g(\lambda)-g(1)\bigr)}\)};
 \foreach \y in {-1,0,1,2}{
   \draw[black!16] (0,\y)--(20,\y);
   \node[left] at (0,\y) {\(\y\)};}
 \draw[black!55] (0,2)--(0,-1.2)--(20,-1.2);
 \foreach \x/\lab in {0/1,5/1.005,10/1.010,15/1.015,20/1.020}{
   \draw[black!55] (\x,-1.2)--(\x,-1.296) node[below,text=black] {\(\lab\)};}
 \draw[black!60,densely dashed] (8.817680,-1.2)--(8.817680,1.550442);
 \draw[link,line width=1.1pt] plot coordinates {
(0.000000,0.000000) (0.312500,0.107948) (0.625000,0.212001)
(0.937500,0.312160) (1.250000,0.408424) (1.562500,0.500793)
(1.875000,0.589268) (2.187500,0.673848) (2.500000,0.754533)
(2.812500,0.831324) (3.125000,0.904220) (3.437500,0.973221)
(3.750000,1.038328) (4.062500,1.099540) (4.375000,1.156857)
(4.687500,1.210280) (5.000000,1.259807) (5.312500,1.305440)
(5.625000,1.347179) (5.937500,1.385022) (6.250000,1.418971)
(6.562500,1.449025) (6.875000,1.475184) (7.187500,1.497449)
(7.500000,1.515819) (7.812500,1.530294) (8.125000,1.540874)
(8.437500,1.547560) (8.750000,1.550351) (9.062500,1.549247)
(9.375000,1.544248) (9.687500,1.535355) (10.000000,1.522567)
(10.312500,1.505884) (10.625000,1.485307) (10.937500,1.460835)
(11.250000,1.432468) (11.562500,1.400206) (11.875000,1.364050)
(12.187500,1.324000) (12.500000,1.280054) (12.812500,1.232214)
(13.125000,1.180479) (13.437500,1.124850) (13.750000,1.065326)
(14.062500,1.001908) (14.375000,0.934595) (14.687500,0.863387)
(15.000000,0.788285) (15.312500,0.709289) (15.625000,0.626398)
(15.937500,0.539612) (16.250000,0.448932) (16.562500,0.354358)
(16.875000,0.255889) (17.187500,0.153526) (17.500000,0.047268)
(17.812500,-0.062883) (18.125000,-0.176929) (18.437500,-0.294870)
(18.750000,-0.416705) (19.062500,-0.542434) (19.375000,-0.672057)
(19.687500,-0.805574) (20.000000,-0.942985)
 };
 \fill[ink] (8.817680,1.550442) circle (1.7pt);
 \node at (10,-2.045) {\(\lambda\)};
 \end{scope}
\end{scope}
\end{tikzpicture}
\caption{Left, the relative growth rate \(g\) across the critical
window. Right, the same curve near \(1\), with \(g(1)\) subtracted
and the vertical scale enlarged by a factor of \(10^5\).
Both plots use the polynomial in \refsec{cert}.}
\label{fig:profile}
\end{figure}

\paragraph{Proof outline.}
For large positive \(\lambda\), the two terms in
\(g'=\Var(q(X))-\E X\) nearly cancel (see~\eqref{variance}).
Integration by parts expresses \(\lambda g\) as \(2\) plus a remainder.
We bound \(g'\) by estimating a combination of the remainder and its derivative.

On the left, the asymptotics in~\cite[Appendix~A]{JW} already
give the sign for large \(r\). A change of density reduces the
estimate for all \(r\ge3\) to a lower bound on one second moment.

On \([-3,3]\) the sign of \(g'\) is the sign of \(ff''-(f')^2\).
We approximate a multiple of \(f\) by a polynomial with error bounds
through the third derivative. Bernstein coefficients certify signs on
whole intervals. Two rational evaluations locate the unique zero.

\sect{The integral and a moment identity}\label{inputs}
Let \(\mathcal A\) be the area under a standard Brownian excursion of
duration one. Define
\begin{gather}
 w_j=\E(\mathcal A^j)/j!,\qquad
 \Psi(t)=\sum_{j\ge0}w_jt^j,\qquad
 F(x,z)=x^3/6-zx^2/2+z^2x/2,\label{kernel}\\
 f_k(z)=\int_0^\infty x^{k-5/2}\Psi(x^{3/2})\ee^{-F(x,z)}
                        \frac{\dd x}{\sqrt{2\pi}},\quad k\ge2,\qquad f=f_2 .
 \label{fk}
\end{gather}
Equations (3.1) to (3.4) of Janson and Warnke~\cite{JW} give this
normalization. In particular, the \(f\) in~\eqref{fk} is the limit
in \refsec{intro}. We follow the numbering in the arXiv versions
of the papers cited here.

For \(p=p_n(\lambda)\), let \(S_k=\sum_i(n^{-2/3}|C_i|)^k\).
The only moment limits needed below are
\begin{equation}\label{input}
 \E S_k\longrightarrow f_k(\lambda)\qquad (k=2,3,4)
\end{equation}
for fixed \(\lambda\). These follow from~\cite[Lemma~3.1 and Theorem~3.2]{JW}.

\begin{lemma}[Third moment]\label{third}
For all real \(\lambda\), \(f_3(\lambda)=2+2\lambda f(\lambda)\).
\end{lemma}
\begin{proof}
Janson and Spencer~\cite[Remark~4.4]{JS} obtained this identity.
We derive it directly from~\eqref{input}. Put \(s=|C(v)|\)
and \(b=-n\log(1-p)\). Removing a second fixed vertex
and comparing the two laws of the component of \(v\) gives
\begin{equation}\label{rath}
 \E[(1-s/n)\ee^{bs/n}]=1-1/n.
\end{equation}
For \(n\ge2\) and \(0<p<1\), write \(a_m(k)=\Prob_{G(m,p)}(|C(v)|=k)\)
for \(m=n-1,n\), with \(a_{n-1}(n)=0\). Compute the probability
that \(C(v)\) has size \(k\) and misses the second vertex in two ways.
Symmetry gives \(a_n(k)(n-k)/(n-1)\). Removing the vertex first
gives \(a_{n-1}(k)(1-p)^k\), since all \(k\) edges back to the
removed vertex must be absent. Equate the two expressions, multiply by
\((1-p)^{-k}\) and sum over \(k=1,\ldots,n\). This proves~\eqref{rath},
which is also the case \(j=-1\) of~\cite[Proposition~1.1]{Rath}.

For fixed \(\lambda\), \(b=1+\lambda n^{-1/3}+O(n^{-1})\).
Uniformly on \(0\le y\le1\),
\[
 (1-y)\ee^{by}
 =1+(b-1)y+\bigl(-1/2+(b-1)^2/2\bigr)y^2+O(y^3).
\]
By symmetry, \(\E s^j=n^{2(j+1)/3-1}\E S_{j+1}\) for \(j=1,2,3\).
Subtract one in~\eqref{rath}, multiply by \(n\) and take limits.
The expected remainder after scaling is \(O(\E s^3/n^2)=O(n^{-1/3})\) by~\eqref{input}. Hence
\(-1=\lambda f-f_3/2\).
\end{proof}

\sect{Excursion moments and a signed remainder}\label{weights}
We use the Tak\'acs recurrence~\cite{Takacs} in the normalization of
Janson~\cite[eqs.~(6)--(7)]{Areas},
\begin{align}
 K_0&=-\tfrac12,\qquad
 K_m=\tfrac{3m-4}{4}K_{m-1}+\sum_{j=1}^{m-1}K_j K_{m-j}
 \quad(m\ge1),\label{tak}\\
 w_m&=\frac{4\sqrt\pi\,2^{-m/2}K_m}{\Gamma((3m-1)/2)} .
 \label{w}
\end{align}
In particular \(K_1=1/8,\ K_2=5/64\), all \(K_m\) with \(m\ge1\)
are positive, and
\[
 w_0=1,\quad w_1=\sqrt{\pi/8},\quad w_2=5/24,\quad w_3=5w_1/64.
\]

\begin{lemma}\label{ratios}
For \(m\ge3\),
\[
 \frac{3(m-1)}4\le R_m:=\frac{K_m}{K_{m-1}}
 \le \frac{3(m-1)}4+\frac5{8m}.
\]
The upper bound holds also for \(m=2\).
\end{lemma}
\begin{proof}
Write \(E_m=R_m-3(m-1)/4\). For \(m\ge3\) the two end
terms in the convolution are distinct, so
\[
 E_m=\sum_{j=2}^{m-2}\frac{K_jK_{m-j}}{K_{m-1}}\ge0 .
\]
For the upper bound we have \(R_2=5/8,\ E_3=0,\ E_4=5/96\).
Suppose \(m\ge5\) and the upper bound holds through \(m-1\).
Put \(v_i=5/(6i(i-1))\). Multiplying the ratio bounds gives,
for \(2\le j\le m-2\),
\[
 K_j\le K_2(3/4)^{j-2}(j-1)!\prod_{i=3}^{j}(1+v_i),
 \qquad
 \frac{K_{m-j}}{K_{m-1}}\le
 (4/3)^{j-1}\frac{(m-j-1)!}{(m-2)!}.
\]
Only ratios with index at least three occur in the second product.
Since \(\sum_{i\ge3}v_i=5/12\), the first product is at most \(12/7\)
by \(1+v\le(1-v)^{-1}\) for \(0\le v<1\) and
\(\prod(1-v_i)\ge1-\sum v_i\).
Thus the corresponding term in the sum for the excess is at most
\((5/48)\binom{m-2}{j-1}^{-1}\) times this product.
At \(j=2\) the product is one, and symmetry gives the same estimate
at \(j=m-2\). The \(m-5\) remaining binomial coefficients are at least
\(\binom{m-2}2\). Thus
\[
 E_m\le\frac5{48}\left(\frac2{m-2}
       +\frac{24(m-5)}{7(m-2)(m-3)}\right)<\frac5{8m}.
\]
Indeed \(6(m-2)(m-3)-2m(m-3)-24m(m-5)/7
=4((m-6)^2+27)/7\). This proves the induction step.
\end{proof}

The integration by parts on the positive tail leaves a remainder
whose coefficients change sign at degree four. Write
\[
 \mathcal D(t)=t\Psi'(t)-(2+t^2/12)\Psi(t)
              =\sum_{m\ge0}\delta_m w_m t^m .
\]
We first work with formal power series.
\begin{lemma}\label{delta}
For \(m\ge4\) one has \(1/(9(m-2))\le\delta_m<2/m\).
Consequently \(\mathcal D=P-Q\), where
\begin{align}
 Q(t)&=2+w_1t+t^2/12+w_1t^3/192,\label{Q}\\
 P(t)&=\sum_{m\ge4}\delta_m w_m t^m,\qquad
 0\le P(t)\le\min\{1/2,24/t^2\}\Psi(t)\quad(t>0).\label{P}
\end{align}
The series for \(\Psi\) is entire and, for \(t\ge0\),
\begin{equation}\label{growth}
 \Psi(t)\le4(1+t^{8/3})\ee^{t^2/24}.
\end{equation}
\end{lemma}
\begin{proof}
By the gamma recurrence and~\eqref{w}, for \(m\ge3\)
\[
 \delta_m=m-2-\frac{w_{m-2}}{12w_m}
   =m-2-\frac{(3m-3)(3m-5)(3m-7)}{48R_mR_{m-1}} .
\]
The terms up to degree three give \(-Q\), with \(\delta_3=-1/15\).
For \(m\ge4\), substitute the lower bounds from Lemma~\ref{ratios}
into the last fraction. Since \((3m-5)(3m-7)=9(m-2)^2-1\), this
gives \(\delta_m\ge1/(9(m-2))\). For the reverse estimate write
\(v_m=5/(6m(m-1))\), so \(R_m\le3(m-1)(1+v_m)/4\).
The inequality \(1/((1+u)(1+v))\ge1-u-v\) for \(u,v\ge0\) gives
\[
 \delta_m\le\frac1{9(m-2)}+(m-2)(v_m+v_{m-1})
       =\frac1{9(m-2)}+\frac5{3m}<\frac2m .
\]
In particular for \(j\ge2\),
\begin{equation}\label{two}
 \frac1{12j}<\frac{w_{j+2}}{w_j}
  =\frac1{12(j-\delta_{j+2})}
  \le\frac1{12(j-2/(j+2))}.
\end{equation}
Thus the even and odd parts of the series both converge everywhere.
For \(j\ge4\), \(\delta_jw_j<24w_{j+2}\) and \(\delta_j<1/2\),
which proves~\eqref{P} by summation.

The ratios \(w_{j+2}/w_j\) for \(j\ge1\) are at most \(1/12\),
using \(w_3/w_1=5/64\) at \(j=1\). Hence
\(\Psi(1)\le1+(12/11)(w_1+w_2)<4\). For \(t>0\),
\(\mathcal D(t)\le\Psi(t)/2\) gives
\(t\Psi'(t)\le(5/2+t^2/12)\Psi(t)\).
Integrating the logarithmic inequality from \(1\) to \(t\ge1\) gives
\(\Psi(t)\le4t^{5/2}\ee^{t^2/24}\), which implies~\eqref{growth}.
For \(0\le t\le1\) use monotonicity.
\end{proof}

It follows that, at infinity, the integrands in~\eqref{fk} are bounded
by a polynomial times \(\exp(-x^3/8+O(x^2+x))\), locally uniformly in
\(z\in\mathbb C\). At zero the worst singularity is \(x^{-1/2}\).
The same bounds with additional polynomial factors apply to parameter
derivatives of every fixed order. Thus the \(f_k\) are entire and
\begin{equation}\label{deriv}
 f_k'=\tfrac12 f_{k+2}-\lambda f_{k+1}
 \quad\text{on }\R .
\end{equation}

\sect{Analytic control outside the central interval}\label{analysis}
Write \(t=x^{3/2}\) and
\[
 I_\lambda[B]=\int_0^\infty B(x^{3/2})\ee^{-F(x,\lambda)}
                         \frac{\dd x}{\sqrt{2\pi x}}.
\]
Thus \(f=I_\lambda[\Psi]\). Let \(X\) have the probability density
obtained by dividing the integrand by \(f\). In each expectation the
law of \(X\) corresponds to the indicated real \(\lambda\).
With \(q(x)=x^2/2-\lambda x\), differentiation gives
\begin{equation}\label{variance}
 g=\E q(X),\qquad g'=\Var(q(X))-\E X .
\end{equation}
The term \(-\E X\) comes from differentiating \(q\) itself.
By Lemma~\ref{third},
\begin{equation}\label{mean}
 \E X=2\lambda+2/f,\qquad
 g\ge\tfrac12(\E X)^2-\lambda\E X=\E X/f>0 .
\end{equation}
In particular \(f\) is increasing.

\subsection{The negative tail}
Let \(\lambda=-r\), \(r\ge3\). Since \(f_3>0\) and
\(f_3'=\tfrac12 f_5+r f_4>0\), Lemma~\ref{third} and its derivative give
\begin{equation}\label{leftsimpler}
 rf(-r)<1,\qquad rg(-r)<1.
\end{equation}
The second inequality follows from \(f_3'(-r)=2f(-r)-2rf'(-r)\).
Set \(a=r^{-3},\ V=r^2 X,\ Z=V+aV^2/2\). Then \(Z=rq(X)\),
so \(0\le\E V\le\E Z<1\) and
\begin{equation}\label{z}
 r^2g'(-r)=\E Z^2-(\E Z)^2-\E V>\E Z^2-2.
\end{equation}
The unnormalized density of \(V\) is
\[
 \frac{\ee^{-v/2}}{\sqrt{2\pi v}}\,
 \Psi(av^{3/2})\exp(-av^2/2-a^2v^3/6)
\]
with integral \(rf(-r)\). Let \(Y\) have the
\(\chi^2_5\) law. Multiplying the \(\chi^2_1\) density by \(v^2\)
gives three times the density of \(Y\). Jensen's inequality for the excursion area gives
\(\Psi(t)\ge\ee^{w_1t}\). As \(rf(-r)<1\), we get a lower bound by integrating against the
unnormalized density
\[
 \E Z^2\ge 3\,\E\exp\left(
 2\log(1+aY/2)+w_1aY^{3/2}-aY^2/2-a^2Y^3/6\right).
\]
We first apply \(\log(1+u)\ge u-u^2/2\) for \(u\ge0\), then
\(\ee^v\ge1+v\) for all real \(v\).
From \(\E Y^b=2^b\Gamma(5/2+b)/\Gamma(5/2)\) for \(b\ge0\) we get
\(\E Y=5,\ \E Y^2=35,\ \E Y^3=315\) and \(w_1\E Y^{3/2}=8\).
Since \(0<a\le1/27\),
\begin{equation}\label{leftmoment}
 \E Z^2\ge3\left(1-\frac92 a-\frac{245}4 a^2\right)
 \ge \frac{2185}{972}.
\end{equation}
By~\eqref{z}, \(r^2g'(-r)>241/972\).

\subsection{The positive tail}
\paragraph{A lower bound at three.}
Set \(U(t)=t^{-2}\ee^{-t^2/24}(\Psi(t)-1-w_1t)\) for \(t>0\).
The decomposition \(\mathcal D=P-Q\) gives
\[
 U(0+)=w_2,\qquad
 U'(t)=\ee^{-t^2/24}\bigl(w_3+t^{-3}P(t)\bigr)
 \ge w_3\ee^{-t^2/24}.
\]
Integrate from zero to \(t\). To replace the upper limit in the
Gaussian integral by infinity, observe that
\(\int_t^\infty \ee^{-y^2/24}\dd y\le(12/t)\ee^{-t^2/24}\)
and \(12w_3=15w_1/16\). Restoring the term \(w_1t\) therefore
covers the missing tail. Thus
\[
 \frac{\Psi(t)\ee^{-t^2/24}}{t^2}
 \ge w_2+w_3\sqrt{6\pi}
 =\frac5{24}+\frac{5\pi\sqrt3}{128}>\frac25 .
\]
Use \(F(x,3)-x^3/24=x(x-6)^2/8\) and restrict to \(4\le x\le8\).
Applying the arithmetic-geometric mean inequality to the integrands
at \(x=6+u\) and \(x=6-u\) yields
\begin{align*}
 f(3)&>\frac25\int_4^8 x^{5/2}\ee^{-x(x-6)^2/8}
                           \frac{\dd x}{\sqrt{2\pi}}\\
 &\ge\frac25\int_{-2}^2(36-u^2)^{5/4}\ee^{-3u^2/4}
                       \frac{\dd u}{\sqrt{2\pi}}
 >\frac25\cdot75\cdot\frac45=24 .
\end{align*}
Indeed \(32^{5/4}>75\). By symmetry it suffices to bound the omitted tail for
\(u\ge2\), where multiplying the Gaussian by \(u/2\) gives an upper
bound. The normalized integral
of the Gaussian on \([-2,2]\) is thus at least
\(\sqrt{2/3}-2\ee^{-3}/(3\sqrt{2\pi})>4/5\)
using \(\pi>3,\ \ee>8/3\).

\paragraph{Removing the leading term.}
Put \(J_\lambda=I_\lambda[\mathcal D]\) and write \(J=J_\lambda,\ I=I_\lambda\). If \(h\) denotes the unnormalized
density of \(X\), then \(xh(x)\to0\) at both endpoints by~\eqref{growth}.
The identity \(t\Psi'=(2+t^2/12)\Psi+\mathcal D\) and
the bound \(|\mathcal D|\le Q+\Psi/2\) imply that the derivative
is integrable.
Integrating \(8(xh)'\) over the positive axis gives
\[
 0=4f+12 I[t\Psi']-4 f_5+8\lambda f_4-4\lambda^2 f_3
  =28f+12J-3 f_5+8\lambda f_4-4\lambda^2 f_3.
\]
Indeed \(x\partial_x F=x(x-\lambda)^2/2\) and \(t^2=x^3\).
Use \(f_5=2f_3'+2\lambda f_4\), \(f_3'=2f+2\lambda f'\) and
\(f_4=2f'+2\lambda f_3\) to obtain \(8\lambda f'=16f+12J\).
Consequently
\begin{align}
 \lambda g&=2+\frac{3J}{2f}\le 2+\frac34<3,\label{gupper}\\
 \lambda^2g'&=-2+\frac{3}{2f}
       \bigl(\lambda J'-(1+\lambda g)J\bigr).\label{residual}
\end{align}
Here \(J\le I[P]\le f/2\). We may differentiate under the integral
in~\eqref{residual} by~\eqref{P} and~\eqref{growth}.

Suppose now that \(\lambda\ge3\). Then \(f\ge f(3)>24\) and
\begin{equation}\label{centered}
 \E(X-2\lambda)^2=2g-4\lambda/f\le6/\lambda .
\end{equation}
For an upper bound on the contribution of \(P\), discard the nonpositive
term \(-(1+\lambda g)I[P]\) and retain only \(x>2\lambda\) in
\(I[P]'\), since only there is the factor \(q(x)\) positive.
On this set \(P/\Psi\le24/x^3\), so
\begin{align}
 \frac{\lambda I[P]'-(1+\lambda g)I[P]}{f}
 &\le12\lambda\,\E\frac{(X-2\lambda)_+}{X^2}\notag\\
 &\le\frac{3}{2\lambda}\left(\sqrt{6/\lambda}+2/f\right)
 \le\tfrac12(\sqrt2+1/12)<\tfrac34 .\label{pos}
\end{align}
The second line uses \(2y_+=|y|+y\), Cauchy--Schwarz,
\eqref{centered} and~\eqref{mean}.

For \(-Q\) we keep part of the Gaussian in the integrand.
Put \(z=\lambda\sqrt x\) and
\(s=\sqrt{x/6}(3\lambda/2-x)\). Then
\(F=s^2+z^2/8\) and \(-\lambda q=z^2/4+\sqrt6\,zs/2\).
Use \(1+\lambda g\le15/4\) and \(s\ee^{-s^2}\le1/\sqrt{2\ee}\)
to obtain
\[
 (1+\lambda g-\lambda q)\ee^{-s^2}
 \le\frac{15}4+\frac{z^2}4+\frac{\sqrt3}{2\sqrt\ee}z
 \le\frac92+\frac{3z^2}8 .
\]
The last step uses \(\sqrt3\, z/(2\sqrt\ee)\le z^2/8+3/(2\ee)\).
For \(s_j=(1+3j)/2\) put
\(B_j(\lambda)=([t^j]Q)\,\Gamma(s_j)(8/\lambda^2)^{s_j}/\sqrt{2\pi}\).
By the gamma integral,
\begin{align*}
 (1+\lambda g)I[Q]-\lambda I[Q]'
 &\le\int_0^\infty (9/2+3\lambda^2x/8)Q(x^{3/2})\ee^{-\lambda^2x/8}
                 \frac{\dd x}{\sqrt{2\pi x}}\\
 &=\sum_{j=0}^3(9/2+3s_j)B_j(\lambda)
 \le\sum_{j=0}^3(9/2+3s_j)B_j(3).
\end{align*}
Evaluated at three, the four \(B_j\) are
\(4/3,\ 16/81,\ 160/2187,\ 1024/59049\), respectively.
The weighted sum is \(226544/19683<12\). Combining this with
\eqref{pos} in~\eqref{residual} gives
\[
 \lambda^2g'<-2+\tfrac32\left(\tfrac34+\tfrac{12}{24}\right)=-\tfrac18 .
\]

\sect{The sign of the derivative on the central interval}\label{cert}
For a smooth function \(y\) put \(H_y=yy''-(y')^2\), so that
\(H_y'=yy'''-y'y''\). The rescaling \(\Phi=\sqrt{2\pi}\,f/8\)
leaves \(g\) unchanged. Since \(g'=H_\Phi/\Phi^2\), we can
work entirely with the numerator.

\begin{prop}\label{compact}
We have \(\Phi(3)>11\), and
\begin{align*}
 H_\Phi&>0 &&\text{on }[-3,1],\\
 H_\Phi'&<0 &&\text{on }[7/8,9/8],\\
 H_\Phi&<0 &&\text{on }[9/8,3].
\end{align*}
The enclosures in Table~\ref{numbers} hold at the resulting unique zero
of \(H_\Phi\) in \([-3,3]\).
\end{prop}

\begin{table}[htbp]
\centering
\caption{Certified enclosures. A row \((y,d,a,b)\) means
\(a\le10^d y\le b\). Both endpoints for \(\ls\) are strict.}
\label{numbers}
\smallskip\small
\begin{tabular}{@{}lcrr@{}}
\toprule
\(y\)&\(d\)&\(a\)&\(b\)\\
\midrule
\(\ls\)&27&1008817680289224291912063856&1008817680289224291912063857\\
\(\gs\)&27&1134890488069183332694122077&1134890488069183332694122081\\
\(\fs\)&18&5403697785910703187&5403697785910703188\\
\(\cs\)&18&398820358094747696&398820358094747697\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Proof of Proposition~\ref{compact}.}
We approximate \(\Phi\) and its first three derivatives by a
polynomial and its derivatives, keeping track of the error at each step. The only
computations needed are rational operations and integer square roots.
The \href{https://github.com/arturfse/math/blob/main/01-susceptibility-peak/source/anc/checks/exact.py}{integer verifier \texttt{exact.py}}
implements the calculation below.

\subsection{Polynomial construction}
With \(x=16u^2\) and \(\alpha=2048/3\), formula~\eqref{fk} becomes
\begin{equation}\label{phi}
 \Phi(z)=\int_0^\infty \Psi(64u^3)
       \exp(-\alpha u^6+128zu^4-8z^2u^2)\dd u.
\end{equation}
Use the cutoffs \(J=900\) and \(N=384\). Denote by \(\Phi_J\)
the integral over \(0\le u\le1\) with \(\Psi(64u^3)\) replaced by
\(\sum_{j=0}^J W_j u^{3j}\), where \(W_j=64^jw_j\).
Write
\[
 M_s=\int_0^1u^s\ee^{-\alpha u^6}\dd u,\qquad
 T_m=\sum_{j=0}^J W_j M_{2m+3j}\quad(0\le m\le 2N).
\]
On this finite interval the two parameter-dependent exponential
series in~\eqref{phi} converge absolutely and locally uniformly.
Multiplying the series gives, for \(0\le n\le N\),
\begin{equation}\label{coeff}
 a_n=[z^n]\Phi_J(z)
   =\sum_{k=0}^{\lfloor n/2\rfloor}
     \frac{128^{n-2k}(-8)^k}{(n-2k)!\,k!}\,T_{2n-3k}.
\end{equation}
The largest moment index needed here is \(4N+3J\).

\subsection{Three analytic truncation bounds}
The bounds below hold uniformly for real \(|\lambda|\le3\), simultaneously
for derivative orders \(0\le d\le3\). Differentiating \(\ee^{-F}\)
gives the multipliers \(1,q,q^2-x,q^3-3xq\), respectively.
Since \(|q|\le176\max(1,u^4)\), each is bounded in absolute value
by \(2^{23}\max(1,u^{12})\).

\paragraph{The interval \(u>1\).}
Here \(F-x^3/24=x(x-2\lambda)^2/8\ge200u^6\), since \(x=16u^2\)
and \(x-2\lambda\ge10u^2\). Also
\((64u^3)^{8/3}=2^{16}u^8\).
By~\eqref{growth} the error is bounded by
\[
 2^{42}\int_1^\infty u^{20}\ee^{-200u^6}\dd u
 \le 2^{42}\ee^{-200}/1180<2^{-180}.
\]
We used \(u^6\ge1+6(u-1)\) and \(\log u\le u-1\).

\paragraph{Excursion series on \(0\le u\le1\).}
By~\eqref{two}, \(W_{j+2}/W_j\le4096/[12(j-2/(j+2))]<1/2\)
for \(j\ge899\). The integer bounds below give \(W_{899}+W_{900}<10^{10}\).
For each parity the sum of the omitted coefficients is thus at most
the last coefficient retained for that parity. The discarded series is bounded by
\(10^{10}u^{2703}\). Now \(F\ge x^3/24=512u^6/3\), and
\(u^{2703}\exp(-512u^6/3)\) is increasing on \([0,1]\).
The error is at most \(2^{23}\cdot 10^{10}\exp(-512/3)<2^{-180}\).

\paragraph{Taylor series in \(z\).}
On \(|z|=6\), writing \(b=\Re z\), completion of the square gives
\[
 \Re(zx^2/2-z^2x/2)=bx^2/2-xb^2+18x\le x^3/16+18x .
\]
Combining this with~\eqref{growth} leaves
\(-x^3/16+18x\le48\sqrt6<118\) in the exponent.
The truncated excursion polynomial has nonnegative coefficients,
so \(|\Phi_J(z)|\le4(1+16^4)\ee^{118}<2^{207}\).
By Cauchy's estimate the remainder and each of its first
three derivatives are bounded in absolute value by
\[
 2^{207}\sum_{n\ge385}n^3 2^{-n}
 \le3\cdot 2^{207}\cdot385^3\cdot2^{-385}<2^{-150}.
\]
Here \((386/385)^3/2<2/3\). All numerical bounds involving \(\ee\)
above follow from \(8/3<\ee<11/4\), by the exponential series.

\subsection{Directed rounding by integer division}
Take \(S=2^{1320}\). Store an interval as two integers \((l,h)\)
meaning \([l/S,h/S]\). Round the lower endpoint down and the upper
endpoint up, even for negative summands. For nonnegative intervals
multiply corresponding endpoints and divide by \(S\) to restore the scale. In~\eqref{coeff} a factor \(v/d\) with
\(v\in\mathbb Z\), \(d>0\), acting on a scaled pair \((L,U)\), gives
\[
 \left(\left\lfloor\frac{\min(vL,vU)}d\right\rfloor,\ %
       \left\lceil\frac{\max(vL,vU)}d\right\rceil\right).
\]
It remains to enclose the nonrational inputs.

\paragraph{The weights.}
Let \(\beta=\sqrt{\pi/2}\). In Machin's identity
\(\pi=16\arctan(1/5)-4\arctan(1/239)\), take 320 terms of each
alternating series, flooring each signed term after multiplication by
\(S\). Since \(5^{641}>S\), each omitted tail has magnitude less than
one unit. Thus the computed integer differs from \(S\pi\) by less
than \(20(320+1)<6500\). Take integer square roots of the bounds for
\(S^2\pi/2\) and add one to the upper root. This encloses
\(S\beta\). The same calculation gives \(\pi<22/7\).

Put \(u_j=8^jK_j\) for \(j\ge1\). By~\eqref{tak}, \(u_1=1\) and
\(u_j=2(3j-4)u_{j-1}+\sum_{i=1}^{j-1}u_i u_{j-i}\) for \(j\ge2\).
Set
\(v_j=4\cdot4^j2^{\lfloor j/2\rfloor}u_j\).
The half-integer gamma formula in~\eqref{w} gives \(W_0=1\) and
\[
 W_j=\begin{cases}
 2v_j\beta/((3j-3)/2)!, & j\text{ odd},\\
 v_j4^m m!/(2m)!,\quad m=(3j-2)/2, & j\ge2\text{ even}.
 \end{cases}
\]
The routine \texttt{weights} checks the ratio bound through \(J\)
and the two final weights.

\paragraph{The moments.}
For \(B_s=\ee^\alpha M_s\), integration of the derivative of
\(u^{s+1}\ee^{\alpha(1-u^6)}\) gives
\begin{equation}\label{B}
 B_s=\frac{1+4096B_{s+6}}{s+1}.
\end{equation}
Since \(B_{s+6}\le B_s\), for \(15000\le s\le15005\) we have
\(0\le B_s\le1/(s+1-4096)<1\).
We may therefore initialize all six entries with \([0,1]\) and apply~\eqref{B} down to
zero. Enclose \(\ee^\alpha\) by summing its series through degree
3500 using successive term ratios \(\alpha/j\). Adding the last retained term once more to
the upper bound covers the tail, since all subsequent ratios are below
\(1/2\). Divide the \(B_s\) intervals by this positive enclosure.

\paragraph{Propagation to derivatives.}
Write the intervals obtained from~\eqref{coeff} as
\([l_n/S,h_n/S]\). Define the polynomial
\(p(z)=\sum_{n=0}^N(l_n/S)z^n\) and weights \(b_n=3^n\max(1,n^3)\).
The routine \texttt{polynomial} verifies
\[
 \sum b_n(h_n-l_n)<S2^{-140},\qquad \sum b_n|l_n|<S2^{20}.
\]
These weights bound the absolute value of every derivative of \(z^n\) of order at most
three on \([-3,3]\). Including the three truncations, we have
\[
 \|p^{(d)}\|_\infty<2^{20},\qquad
 \|\Phi^{(d)}-p^{(d)}\|_\infty
 <2\cdot2^{-180}+2^{-150}+2^{-140}<\eta:=2^{-139}.
\]
Each of \(H_y,H_y'\) is a difference of two products. Consequently
\begin{equation}\label{budget}
 \max\{\|H_\Phi-H_p\|_\infty,\|H_\Phi'-H_p'\|_\infty\}
 \le4\cdot2^{20}\eta+2\eta^2<2^{-110}.
\end{equation}

\subsection{Signs on closed intervals and isolation of the root}
To bound a polynomial \(V\) of degree at most \(d\) from below on
\([a/8,b/8]\), form the two polynomials
\[
 D_d(t)=[8(1+t)]^d,\qquad
 R_d(t)=D_d(t)V\left(\frac{a+bt}{8(1+t)}\right).
\]
The minimum of the ratios \([t^i]R_d/[t^i]D_d\) bounds \(V\) from
below. Indeed, subtracting the minimum times \(D_d\) from \(R_d\)
leaves a polynomial with nonnegative coefficients. It is nonnegative for every
\(t\ge0\). The substitution covers the interval except for the right endpoint,
where the bound follows by continuity. The ratios are the Bernstein
coefficients of the polynomial on the given interval.

Apply this test using the integer coefficient arrays of \(S^2H_p\)
and \(S^2H_p'\), dividing the ratios by \(S^2\). Process the coefficients in descending order. For each
coefficient \(v\), the Horner step multiplies
the denominator by \(8(1+t)\), then replaces the numerator by
\((a+bt)R+vD_{\rm new}\). The routine \texttt{bernstein} yields the
following lower bounds, rounded down.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Interval & \(V\) & \(d\) & Lower bound\\
\midrule
\([-3,1]\)    & \(H_p\)   & 766 & \(0.00098266\)\\
\([7/8,9/8]\) & \(-H_p'\) & 765 & \(0.57636625\)\\
\([9/8,3]\)   & \(-H_p\)  & 766 & \(0.17212082\)\\
\bottomrule
\end{tabular}
\end{center}
All three bounds exceed \(2^{-110}\), proving the signs by~\eqref{budget}.
Horner evaluation gives \(p(3)-\eta>11\), so \(\Phi(3)>11\)
and \(f(3)=4\Phi(3)/\beta>35\). This last inequality checks the
normalization. Neither tail estimate depends on it.

Let the rescaled endpoints in the first row of Table~\ref{numbers} be \(l\) and \(h\). Direct rational evaluation with outward
rounding gives \(H_p(l)>2^{-110}\) and \(H_p(h)<-2^{-110}\).
This isolates the zero. On \([l,h]\) evaluate \(p,p',H_p'\) by interval
Horner and enlarge by \(\eta,\eta,2^{-110}\), respectively. Since the argument is nonnegative, the product of
\([A,B]\) and \([l,h]\) has endpoints \(\min(lA,hA)\) and \(\max(lB,hB)\).
The remaining rows follow by interval substitution in
\[
 f=4\Phi/\beta,\qquad g=\Phi'/\Phi,\qquad
 \cs=-H_\Phi'(\ls)/\Phi(\ls)^2
\]
evaluated at \(\lambda=\ls\). The last equality uses \(H_\Phi(\ls)=0\).
The program checks that the denominators are positive.
This completes the proof of Proposition~\ref{compact}.\hfill\(\square\)

\begin{proof}[Proof of Theorem~\ref{main}]
As \(\Phi>0\), \(g'=H_\Phi/\Phi^2\).
Proposition~\ref{compact} shows that \(H_\Phi\) has opposite signs
at \(1\) and \(9/8\) and decreases strictly between them. The other
two sign tests exclude further zeros on \([-3,3]\).
The estimates~\eqref{tails} from \refsec{analysis} cover the two
remaining half-lines. The crossing is simple since \(H_\Phi'(\ls)<0\).
The bounds for \(\ls\) follow from Table~\ref{numbers}.
\end{proof}

\sect{Checking the proof}\label{reproduce}
\paragraph{Lean formalization.}
The Lean~4 statement
\href{https://github.com/arturfse/math/blob/main/01-susceptibility-peak/formal/Susceptibility/Graph/Article.lean}{\texttt{Susceptibility.Graph.theorem11}} concerns the function \(f\)
in~\eqref{fk} with coefficients given by~\eqref{tak} and~\eqref{w}.
Lean proves the bounds in~\eqref{tails} and the strict
interval for \(\ls\) in Table~\ref{numbers}. For Lemma~\ref{third}
the formal proof uses an integral equation derived from the
recurrence in place of the graph argument in \refsec{inputs}.
The identification of the integral with a random graph limit and
the interpretation of the coefficients as excursion moments
come from the cited papers. The Lean proof does not formalize
those probabilistic results.

\paragraph{Numerical checks.}
The program \texttt{exact.py} starts from the recurrence for the
excursion moments and needs no tables of special functions.
A failed check raises an exception even under Python optimization.

For a separate calculation of the signs on \([-3,3]\) and the bounds
in Table~\ref{numbers}, run \href{https://github.com/arturfse/math/blob/main/01-susceptibility-peak/source/anc/checks/arb_verify.py}{\texttt{arb\_verify.py}}. It uses the linear excursion recurrence~\cite[eqs.~(4)--(5)]{Areas},
whole-line gamma integrals, and subdivision with Arb ball arithmetic
\cite{Arb}. Both programs use the same analytic representation
and tail estimates. Each program checks containment before printing
the endpoints in the table.

\paragraph{Conversion of the linear recurrence.}
With \(\gamma_j\) as in~\cite[eqs.~(4)--(5)]{Areas}, the integer
arrays \texttt{a} and \texttt{u} in this second program represent
\(A_0=1\) and, for \(j\ge1\),
\[
 A_j=\frac{16^j\Gamma(3j+1/2)}{j!\,\Gamma(j+1/2)},\qquad
 U_j=\frac{16^j\gamma_j}{j!}=2\cdot576^jK_j .
\]
The notation is local to this calculation. The entry of \(U_j\)
at index zero is unused.
Applying the gamma recurrence and multiplying (5) of that paper by \(16^j/j!\)
give
\[
 A_j=\frac{12(6j-5)(6j-1)}j A_{j-1},\qquad
 U_j=\frac{12jA_j}{6j-1}-\sum_{i=1}^{j-1}A_iU_{j-i}.
\]
The formula in terms of \(K_j\) follows by comparing (4) with~\eqref{w}.
Thus \(w_0=1\) and \(w_j=2\sqrt\pi\,U_j/
 ((576\sqrt2)^j\Gamma((3j-1)/2))\) for \(j\ge1\).
The program checks that each division in the two recurrences has
zero remainder.

\paragraph{Error bounds for the second program.} In~\eqref{fk} at
\(z=0\) the \(j\)-th summand is \(w_j I_s\), where
\[
 s=2k+3j-3,\qquad
 I_s=\frac{6^{s/6}\Gamma(s/6)}{3\sqrt{2\pi}},\qquad I_{s+6}=s I_s.
\]
For a Taylor polynomial of degree \(448\) we need \(2\le k\le898\). By~\eqref{two}
the ratio of successive terms of either parity is at most
\((3j+1793)/(12(j-2/(j+2)))<1/2\) for \(j\ge1599\).
The terms at \(1599,1600\) thus bound the omitted odd and even
tails, respectively.
Equation~\eqref{deriv} gives the recursion
\(n a_{k,n}=a_{k+2,n-1}/2-a_{k+1,n-2}\)
for \(a_{k,n}=[z^n]f_k\), with negative indices zero.
On \(|z|=5\) completion of the square as in \refsec{cert} leaves
\(-x^3/16+25x/2\le100-x^3/32\) in the exponent. Thus
\[
 |f(z)|\le4\ee^{100}\int_0^\infty x^{-1/2}(1+x^4)\ee^{-x^3/32}\dd x
 \le4\ee^{100}(4+2\cdot32^2/3)<\ee^{120},
\]
by splitting at one and bounding the polynomial factor by \(2x^5\)
above one. Cauchy's bound for the tail, simultaneously through three
derivatives on \([-3,3]\), is
\(3\ee^{120}\cdot449^3(3/5)^{449}<10^{-38}\), using a ratio below \(2/3\).
The program adds this radius after evaluating each differentiated
polynomial. It accepts a subinterval only if the resulting ball certifies
the sign throughout. Otherwise it bisects the interval or reports failure.

\paragraph{Methodology and contact.}
AI assistants, including OpenAI Codex, developed the argument and
wrote the manuscript, verification programs and Lean formalization.
The \href{https://github.com/arturfse/math/tree/main/01-susceptibility-peak}{project repository}
describes the checks. Please send corrections by email or open an
issue on \href{https://github.com/arturfse/math/issues}{GitHub}.

\smallskip
\noindent\emph{Project coordination and correspondence:} Artur Arslanov
(\href{mailto:arthur.arslanoov@gmail.com}{\texttt{arthur.arslanoov@gmail.com}})

\medskip
\noindent{\small
The article and figures are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The \href{https://github.com/arturfse/math/tree/main/01-susceptibility-peak/formal}{Lean project} and
\href{https://github.com/arturfse/math/blob/main/01-susceptibility-peak/VERIFICATION.md}{instructions for reproducing the calculations}
are available separately on GitHub.\par}

\begin{thebibliography}{99}
\small
\setlength{\itemsep}{3pt}
\bibitem{Areas}
S.~Janson.
Brownian excursion area, Wright's constants in graph enumeration,
and other Brownian areas.
\emph{Probab. Surv.} \textbf{4} (2007), 80--145.
\doi{10.1214/07-PS104}. \ax{0704.2289v3}.

\bibitem{JS}
S.~Janson and J.~Spencer.
A point process describing the component sizes in the critical window
of the random graph evolution.
\emph{Combin. Probab. Comput.} \textbf{16} (2007), 631--658.
\doi{10.1017/S0963548306008327}. \ax{math/0505529v1}.

\bibitem{JW}
S.~Janson and L.~Warnke.
On the critical probability in percolation.
\emph{Electron. J. Probab.} \textbf{23} (2018), paper 1, 1--25.
\doi{10.1214/17-EJP52}. \ax{1611.08549v1}.

\bibitem{Arb}
F.~Johansson.
Arb: Efficient arbitrary-precision midpoint-radius interval arithmetic.
\emph{IEEE Trans. Comput.} \textbf{66} (2017), 1281--1292.
\doi{10.1109/TC.2017.2690633}.

\bibitem{Rath}
B.~R\'ath.
A moment-generating formula for Erd\H{o}s--R\'enyi component sizes.
\emph{Electron. Commun. Probab.} \textbf{23} (2018), paper 24, 1--14.
\doi{10.1214/18-ECP126}. \ax{1707.05169v1}.

\bibitem{Takacs}
L.~Tak\'acs.
On a probability problem connected with railway traffic.
\emph{J. Appl. Math. Stochastic Anal.} \textbf{4} (1991), 1--27.
\doi{10.1155/S1048953391000011}.
\end{thebibliography}
\end{document}